\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={The Brauer-Manin Obstruction Explains Every Failure of the Hasse Principle for Curves of Genus at Least Two over Global Function Fields},
  pdfauthor={Dave Goel}
}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\newcommand{\stmtname}{}
\theoremstyle{plain}
\newtheorem*{stmtplain}{\stmtname}
\newenvironment{stmt}[2][]{\renewcommand{\stmtname}{#2}\if\relax\detokenize{#1}\relax\begin{stmtplain}\else\begin{stmtplain}[{#1}]\fi}{\end{stmtplain}}

\title[Brauer--Manin for curves over global function fields]{The Brauer--Manin Obstruction Explains Every Failure of the Hasse Principle for Curves of Genus at Least Two over Global Function Fields}
\author{Dave Goel}
\subjclass[2020]{Primary 14G05, 11G35; Secondary 11G20, 14H25}
\keywords{Brauer--Manin obstruction, Hasse principle, weak approximation, global function fields, curves over finite fields, Jacobians, Frobenius, finite \'etale descent, Mordell--Weil sieve}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25322748}{December 17, 2026}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/WBYAR.JQETT}{mathpreprints.org/WBYAR.JQETT}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
For every smooth projective geometrically integral curve of genus at least two over a global function field, the Brauer--Manin set equals the adelic closure of the rational points. Thus the Brauer--Manin obstruction accounts for every failure of the Hasse principle and of weak approximation for these curves. We prove the remaining constant case. Results of Creutz, Pajwani and Voloch then give the isotrivial case, and Creutz and Voloch proved the nonisotrivial case.

The key is a rigidity theorem over a finite field. Let \(D\) and \(C\) be smooth projective geometrically integral curves, with \(C\) of genus at least two. Every Galois-equivariant map from the geometric points of \(D\) to those of \(C\) whose linear extension preserves principal divisors is a morphism over the ground field followed by a profinite power of Frobenius. This answers Question 1.4 of Creutz and Voloch and proves their conjecture on reduced \'etale descent for constant curves. More generally, for a Galois-equivariant affine homomorphism between the geometric point groups of the Jacobians, it suffices that a positive proportion of the points of \(D\) map into \(C\) along a subsequence of extensions of factorial degree.

We find three Frobenius powers whose pairwise differences have small representatives in a lattice of homomorphisms. A degree comparison forces two such differences to trace the image of the triple product of \(C\) under subtraction. Recovering the three points from the two differences produces the required morphism up to Frobenius.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{6.0}{6.8}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_brauer-manin-curves-global-function-fields/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-17, 21:47 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25322748}{doi:10.5281/zenodo.25322748} (latest \href{https://doi.org/10.5281/zenodo.25322747}{25322747}) $\cdot$ \href{https://github.com/david44hello/paper_brauer-manin-curves-global-function-fields/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04116}{Hexagon 2612.04116}
\item \textbf{2026-12-23, 15:00 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25569071}{doi:10.5281/zenodo.25569071} $\cdot$ \href{https://github.com/david44hello/paper_brauer-manin-curves-global-function-fields/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_brauer-manin-curves-global-function-fields/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 13 of 29 checked statements are proved unconditionally (the subspace dimension count of~Lemma~2.1, Frobenius-norm invertibility in~Section~3.1, three-in-a-ball, small-integral-difference, and degree bounds in~Lemma~3.1, translation vanishing and diagonal extraction in~Section~4.3, compatible truncations in~Section~5.2, and affine-relation, Galois-invariance, equivariance, factorial-approximant, and characteristic-p contraction steps in~Section~6), and 16 (the interpolation step of~Lemma~3.1, good-divisor, uniform-error, divisible-image, and bounded-error limits of~Sections~4.1 and~4.3, the deductions and converse count of~Theorem~B, the reduced-set and etale-descent identities of~Theorem~D, and the nonisotrivial, descent-equation~19, and isotrivial deductions of~Theorem~A) are proved from cited abelian-variety, Weil-bound, lifting, and Brauer--Manin results from~\cite{AV}, \cite{JV}, \cite{Ta}, \cite{WM}, \cite{CV22}, \cite{CV24}, \cite{CV26}, and~\cite{Po} together with unformalized geometric inputs established in~Sections~2--7 of this paper including Riemann--Roch, Bezout, and~Proposition~5.1 hypotheses, passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). Full~Theorems~A, B, and~D, Corollary~C, Lemma~2.1, Proposition~5.1, curves over finite fields, Jacobians, Brauer groups, adelic points, and finite etale descent are not formalized as stated.}
}
\setcounter{footnote}{2}

\newpage
\setcounter{tocdepth}{1}
\tableofcontents

\section{Statements}

\begin{itemize}
\tightlist
\item
  We prove that the Brauer--Manin set of a constant curve of genus at least two over a global function field is the closure of its rational points. This completes the result for curves of genus at least two, including all isotrivial twists.
\item
  We recover a morphism to a curve from two differences in its Jacobian. This gives a positive-density criterion for recognizing morphisms up to Frobenius from homomorphisms of abstract groups of points.
\item
  For a constant curve of genus at least two, the reduced Mordell--Weil sieve and reduced finite \'etale descent both give exactly the closure of the reductions of rational points.
\end{itemize}

Throughout, a curve is smooth, projective and geometrically integral. For a global function field \(K\) let \(\mathbb A_K\) be its ring of adeles. The Brauer--Manin set of a curve \(X/K\) consists of the tuples \((x_v)\in\prod_v X(K_v)\) satisfying \(\sum_v \operatorname{inv}_v \alpha(x_v)=0\) for every \(\alpha\in\operatorname{Br}X\), with the local invariant maps to \(\mathbb Q/\mathbb Z\). Closures are taken in the product topology.

\begin{stmt}{Theorem A}
For every global function field \(K\) and every curve \(X/K\) of genus at least two,
\[
X(\mathbb A_K)^{\mathrm{Br}}=\overline{X(K)}. \tag{1}
\]
In particular, existence of an orthogonal adelic point implies existence of a rational point. Every orthogonal tuple can be approximated simultaneously at any finite set of places by a rational point.
\end{stmt}

The nonisotrivial case, with equality to \(X(K)\) itself, is the theorem of Creutz and Voloch \cite[{Theorem 1.1}]{CV26}. Creutz, Pajwani and Voloch \cite[{\S{}4}]{CPV} give descent from the constant to the isotrivial case. The constant case can have infinitely many rational points, and the closure is important. For example, take \(K=k(C)\) with \(k\) finite \cite[{Remark 1.3, p. 513}]{PV}. The powers of Frobenius applied to the generic point, with exponents running through the factorials, converge to the tuple of its reductions in the local constant fields. This tuple is not diagonal: a diagonal point in \(C(K)\) whose reduction at \(v\) agrees with its own image in \(C(k(v))\) would lie in \(C(k(v))\cap C(K)=C(k)\), which fails at any place \(v\) of degree greater than one.

\subsection{Rigidity}

Let \(k=\mathbb F_q\) have characteristic \(p\), let \(\bar k\) be an algebraic closure and let \(k_n=\mathbb F_{q^n}\subset\bar k\). Write \(F\) for \(q\)-power Frobenius on a variety over \(k\). For \(a\in\widehat{\mathbb Z}\) define \(F^a\) on geometric points by using \(a\bmod n\) on \(k_n\)-points. This defines a permutation and includes inverse Frobenius. The notation does not assert that this permutation is a morphism.

Fix curves \(D,C\) over \(k\) with \(g(C)\ge2\). Put \(B=J_D\), \(J=J_C\). Choose degree-one divisors \(E_D,E_C\) over \(k\), which exist since the Weil bounds give points over extensions of every sufficiently large degree. Use the maps
\[
i:D\longrightarrow B,\quad P\longmapsto[P-E_D],
\qquad j:C\longrightarrow J,\quad y\longmapsto[y-E_C].
\]
Here \(j\) is a closed immersion \cite[{Proposition 2.3}]{JV}. We allow \(D\) of genus zero, when \(i\) is constant. By an equivariant affine homomorphism we mean a map \(z\mapsto u(z)+b\) where \(u:B(\bar k)\to J(\bar k)\) is a group homomorphism commuting with Frobenius and \(b\in J(k)\). In particular there is no assumption of continuity in any geometric topology. Set \(\psi(P)=u(i(P))+b\).

\begin{stmt}{Theorem B}
Suppose there is a sequence \(n_\nu\) tending to infinity such that every positive integer divides all sufficiently late \(n_\nu\), and a constant \(\eta>0\) such that
\[
\#\{P\in D(k_{n_\nu}):\psi(P)\in j(C)\}
\ \ge\ \eta q^{n_\nu} \tag{2}
\]
for every \(\nu\). Then there exist a \(k\)-morphism \(f:D\to C\) and an \(a\in\widehat{\mathbb Z}\) such that
\[
\psi(P)=j(F^a f(P))\quad(P\in D(\bar k)). \tag{3}
\]
Conversely (3) implies (2) for all sufficiently large \(n_\nu\) with any fixed \(0<\eta<1\). In particular one can test a positive proportion on any infinite subsequence of the factorial degrees.
\end{stmt}

\begin{stmt}[{Creutz--Voloch \cite[{Question 1.4}]{CV22}}]{Corollary C}
For \(D\) of arbitrary genus and \(g(C)\ge2\), every Galois-equivariant map \(\varphi:D(\bar k)\to C(\bar k)\) whose linear extension to geometric divisors sends principal divisors to principal divisors is of the form \(F^a f\). Conversely every such composite has this property.
\end{stmt}

Indeed the extension on divisors induces \(u\) on degree-zero classes and \(b=[\varphi_*E_D-E_C]\) gives \(j\varphi=\psi\). Apply Theorem B. Conversely, for a nonconstant morphism the direct image of a principal divisor is the divisor of the norm, also for inseparable maps. For a constant morphism the image is zero. Finally \(F^a\) acts on the coefficients of rational functions by a field automorphism.

\subsection{Context and organization}

Poonen and Voloch \cite[{Conjecture C and Theorem D}]{PV} relate adelic intersections in abelian varieties to obstructions to approximation. For constant curves, Creutz and Voloch \cite[{Theorem 4.2 and Corollary 5.3}]{CV22} identified the reduced obstruction with maps to the Jacobian as above. Their question asks for arbitrary source genus and allows a nontrivial kernel on Jacobians. In contrast, the reconstruction problem discussed in \cite[{Remark 5.5}]{CV22} assumes an isomorphism on the point groups of the Jacobians carrying one curve onto the other.

Sections 2--4 prove Theorem B. Three Frobenius translates give a morphism over a finite field from agreement on many points. The bounded error that remains on the finite group of rational points of the Jacobian over each extension disappears on passage to geometric points. Section 5 gives a second use of triples, using two copies of a formal parameter, to separate diagonal from locally constant points. This gives a direct proof of the dichotomy needed from \cite{CV22} for tuples in the closure of the Jacobian, uniformly in the characteristic. Sections 6--7 give the adelic consequences. We make no claim over number fields or for general higher-dimensional subvarieties.

\section{Two differences determine three points}

Consider the proper morphism
\[
\Delta:C^3\longrightarrow J^2,\qquad
(y_0,y_1,y_2)\longmapsto
\big(j(y_1)-j(y_0),\,j(y_2)-j(y_0)\big). \tag{4}
\]
Let \(W\) be its reduced closed image and let \(W^\circ\) be the open in \(W\) where the two entries are nonzero and different. Its inverse image consists exactly of the ordered triples of pairwise distinct points.

\begin{stmt}{Lemma 2.1}
The restriction \(\Delta^{-1}(W^\circ)\to W^\circ\) is an isomorphism.
\end{stmt}

\begin{proof}
Work first over an algebraically closed extension. For any three points \(P,Q,R\) on \(C\), allowing repetitions, we have
\[
h^0(P+Q+R)\le2. \tag{5}
\]
Here \(h^0(A)\) denotes the dimension of the space of sections of \(\mathcal O_C(A)\). Indeed three independent sections, after removing their common base divisor, would give a morphism with nondegenerate image in the plane. The degree of that image times the degree of the map to it would be at most three. The image would be a conic or a cubic and the map birational, contradicting the genus bound since the arithmetic genus is at most one. The degree product includes any inseparability.

Suppose another triple \((z_0,z_1,z_2)\) has the same image. If \(z_0=y_0\) the triples coincide. Otherwise
\[
z_0+y_i\ \sim\ y_0+z_i,\qquad i=1,2 ,
\]
and in each equivalence the two effective divisors are distinct, since \(y_0\) does not occur on the left. Thus \(h^0(z_0+y_i)\ge2\) for both \(i\). The spaces of functions with poles bounded by these two divisors intersect in the constants, since their common bound is \(z_0\) and \(C\) has positive genus. Their sum has dimension at least three inside the space for \(z_0+y_1+y_2\). This contradicts (5), including when \(z_0=y_1\) or \(z_0=y_2\). This proves uniqueness.

In particular a moving degree-two divisor in a hyperelliptic pencil causes no ambiguity, including in genus two. In consecutive differences \((j(y_1)-j(y_0),j(y_2)-j(y_1))\), which are related to (4) by an invertible integral change of coordinates, reversing the triple and applying the hyperelliptic involution interchanges the two differences. Even when \(y_0+y_2\sim2y_1\) makes them equal, the preceding proof forces the transformed triple to be the original one.

For the tangent assertion identify the tangent spaces of \(J\) by translation. The tangent line from \(y_i\) is the line of evaluation at \(y_i\) in the dual of the space of regular differentials on \(C\) \cite[{Propositions 2.2--2.3}]{JV}. A nonzero vector in the kernel of the differential of (4) would give the same nonzero vector on all three lines. The three evaluations together would then have rank one. For \(A=y_0+y_1+y_2\), Riemann--Roch would give
\[
h^0(A)=4-g(C)+h^0(K_C-A)=4-g(C)+g(C)-1=3,
\]
contradicting (5). Here \(K_C\) denotes a canonical divisor. This argument applies in characteristic two.

The restriction is proper and quasi-finite, hence finite. At every geometric point of \(W^\circ\) the fibre consists of one reduced point by uniqueness and injectivity on tangent spaces. Indeed the maximal ideal in the local fibre algebra has zero cotangent space and vanishes by Nakayama's lemma. The map from the structure sheaf to the finite direct image is surjective by the same lemma on the cokernel, since this holds on geometric fibres. Its kernel vanishes by surjectivity on points and reducedness of \(W^\circ\). This proves the assertion over \(k\).
\end{proof}

\section{Small representatives of Frobenius differences}

\subsection{Lifting and the degree norm}

Put \(\Lambda=\operatorname{Hom}_k(B,J)\), a free abelian group of finite rank \cite[{Theorem 12.5}]{AV}. For each \(n\) there is a \(\lambda_n\in\Lambda\) which agrees with \(u\) on \(B(k_n)\). We use the finite-level lifting step in the proof of \cite[{Theorem 5.1, p. 55}]{CV22}. For clarity, an equivariant group map induces a map of the full \'etale Tate modules, including the \'etale part in characteristic \(p\). Over the perfect field \(k\) the finite torsion group schemes split functorially into their connected and \'etale parts, using the reduced subgroup for the latter. Extend the maps by zero on the connected parts. The integral Tate theorem over finite fields (\cite[{Main Theorem}]{Ta} for \(\ell\neq p\) and \cite[{Part II, Theorem 1}]{WM} for the \(p\)-part), as applied in \cite[{p. 55}]{CV22}, gives an element of \(\Lambda\otimes\widehat{\mathbb Z}\) with these actions. Letting \(N=\exp B(k_n)\), reduction modulo \(N\) gives a representative \(\lambda_n\in\Lambda\) agreeing with \(u\) on \(B[N](\bar k)\) and hence on \(B(k_n)\subset B[N](\bar k)\). In particular this step does not drop the \(p\)-primary geometric points.

Here is also a derivation just from the conclusion of \cite[{Theorem 5.1}]{CV22}. Express each of the finitely many elements of \(B(k_n)\) as a sum of differences of geometric points of \(D\) in the Jacobian. Approximate \(u\circ i\) by reductions of one point of \(J(k(D))\) on the finite union of orbits involved. On this finite set approximation means equality. The point is a morphism \(D\to J\), and its homomorphism on Jacobians agrees with \(u\) on the chosen sums because the translation cancels (see \S{}5.2).

Choose a symmetric very ample bundle \(L\) on \(J\) over \(k\). For instance, tensor a very ample bundle over \(k\) with its pullback under inversion. For \(\lambda\in\Lambda\) put
\[
\|\lambda\|^2=\deg_D(\lambda\circ i)^* L . \tag{6}
\]
This is a positive definite quadratic form on \(V=\Lambda\otimes_{\mathbb Z}\mathbb R\). In fact pulling back the theorem of the cube \cite[{Corollary 6.4}]{AV} along the maps \(\lambda i,\mu i,-\mu i\) gives the parallelogram law by symmetry. Polarization gives a rational symmetric matrix. The degree vanishes on a lattice vector only if \(\lambda i\) is constant, in which case \(\lambda=0\) because the differences of points of \(D\) generate \(B(\bar k)\). Nonnegativity extends from rational to real vectors by continuity. A nonzero kernel would contain a nonzero rational vector. This proves the assertion, including the vacuous case \(B=0\).

Let \(T\) denote postcomposition by \(F\) on \(\Lambda\) and its real extension. Pullback by \(F\) raises the transition functions to the \(q\)-th power, so \(F^*L\simeq L^{\otimes q}\) canonically. Thus
\[
\|Tz\|=\sqrt q\,\|z\|,\qquad
\|(T^n-1)z\|\le(q^{n/2}+1)\|z\|. \tag{7}
\]
In particular \(T^n-1\) is invertible on \(V\). Adding any element of \((T^n-1)\Lambda\) to a representative preserves its action on \(B(k_n)\), since every homomorphism in the lattice is defined over \(k\).

\subsection{Interpolation}

\begin{stmt}{Lemma 3.1}
Fix \(\eta>0\). There exists an integer \(M\ge2\), depending only on \(\eta,D,C,L\) and the chosen defining equations of \(W\) (and independent of \(n,u,b\)), with the following property. Write \(Q=q^n\) and let \(S\subset D(k_n)\) have at least \(\eta Q\) elements, all mapped by \(\psi\) into \(j(C)\). Put
\[
S^*=\{P\in S:[k(\psi(P)):k]> M\}.
\]
If \(S^*\) is nonempty, there are a \(k\)-morphism \(f_n:D\to C\) and an integer \(0\le e_n\le M\) such that
\[
j(f_n(P))=F^{e_n}\psi(P)\quad(P\in S^*). \tag{8}
\]
\end{stmt}

\begin{proof}
Embed \(J^2\) by \(L\boxtimes L\). Choose a finite collection of homogeneous equations cutting out \(W\) in this embedding, of degrees at most \(h\ge1\). Choose \(\epsilon>0\) with \(8h\epsilon^2<\eta\). Cover the compact torus \(V/\Lambda\) by \(N\) images of open balls of radius \(\epsilon/2\). Set \(M=2N\ge2\) since \(N\ge1\). If \(\Lambda=0\) (in particular if \(B=0\)), then \(S^*\) is empty. Among the \(M+1\) elements
\[
(T^n-1)^{-1}T^i\lambda_n\bmod\Lambda,\qquad 0\le i\le M,
\]
three with indices \(i_0<i_1<i_2\) lie in one such image. Use representatives in that same ball. Subtracting the first from the other two and applying \(T^n-1\) gives \emph{integral} homomorphisms
\[
\alpha_s=(T^{i_s}-T^{i_0})\lambda_n-(T^n-1)\gamma_s,\qquad
\gamma_s\in\Lambda,\qquad \|\alpha_s\|\le(\sqrt Q+1)\epsilon
\quad(s=1,2). \tag{9}
\]
Indeed the differences of the representatives have norm at most \(\epsilon\), so (7) applies. The inverse operator is used only on the real space. Subtracting the two representatives with indices \(i_1,i_2\) gives the same estimate for \(\alpha_2-\alpha_1\).

The morphism \(\beta=(\alpha_1 i,\alpha_2 i):D\to J^2\) has degree for the chosen bundle at most \(2(\sqrt Q+1)^2\epsilon^2\le8Q\epsilon^2\), since \(\sqrt Q+1\le 2\sqrt Q\) for \(Q\ge1\). At each point of \(S\) its coordinates are the differences of \(F^{i_s}\psi(P)\) from \(F^{i_0}\psi(P)\), since \(b\) is fixed by \(F\). Therefore \(\beta(S)\subset W\). Any equation of the chosen collection not identically zero on the image pulls back to a nonzero section of degree less than \(\eta Q\) with at least \(\eta Q\) distinct zeros. This is impossible. Consequently \(\beta\) factors through \(W\) since \(D\) is reduced.

At each point of \(S^*\) the three translates are distinct, so \(\beta^{-1}(W^\circ)\) is a nonempty open containing \(S^*\). Apply the inverse of (4) there and take coordinate zero. This defines a rational map over \(k\) extending uniquely to a morphism by smoothness of \(D\) and properness of \(C\). It satisfies (8) with \(e_n=i_0\).
\end{proof}

\section{From many agreements to an identity}

\subsection{A uniform bound for the error image}

Let \(g=g(D)>0\) and \(Q=q^n\). For every \(\rho>0\) there is a bound \(H=H(g,\rho)\), valid for \(Q\ge 6g/\rho\), such that for any homomorphism \(w:B(k_n)\to G\) to an abelian group,
\[
\#\{P\in D(k_n):w(i(P))=c\}\ge\rho Q
\quad\Longrightarrow\quad
\#w(B(k_n))\le H . \tag{10}
\]

Indeed let \(U\) be the set on the left. We can choose at least \((\rho Q/2)^g\) ordered tuples of \(g\) distinct points in \(U\) whose sum \(A\) as a divisor satisfies \(h^0(K_D-A)=0\). After \(r<g\) choices reducing the space of regular differentials vanishing there to dimension \(g-r\), choose a nonzero differential in that space. At most \(2g-2\) points are zeros of this differential. Avoid these and the previous choices, leaving at least \(\rho Q-(3g-3)\ge\rho Q/2\) possibilities. Evaluation at the next point imposes exactly one new independent condition. This gives the asserted count, including for \(g=1\).

By Riemann--Roch each resulting \(A\) has \(h^0(A)=1\). Thus at most \(g!\) of the ordered tuples give any one class \([A-g E_D]\). All the classes lie over \(gc\) under \(w\). Since \(\# B(k_n)\le(\sqrt Q+1)^{2g}\) \cite[{Theorem 19.1}]{AV}, the size of the image is at most \(4^g g!(2/\rho)^g\), as claimed.

For fixed nonzero \(u\) and a sequence of degrees as in Theorem B we have
\[
\#u(B(k_{n_\nu}))\longrightarrow\infty . \tag{11}
\]
The geometric point group of \(B\) is divisible since every positive multiplication map is surjective even in characteristic \(p\) \cite[{Theorem 8.2}]{AV}. Hence its nonzero image is infinite. Every finite list of preimages lies in \(B(k_{n_\nu})\) for all sufficiently large \(\nu\). Together (10) and (11) show that the number of \(P\in D(k_{n_\nu})\) mapping by \(\psi\) into any fixed finite set is \(o(q^{n_\nu})\).

\subsection{The inseparable part of a morphism}

There are only finitely many \(k\)-morphisms \(f:D\to C\) needed to express every nonconstant \(k\)-morphism as \(F^m f\) with \(m\ge0\). To see this, pull back the function field of \(C\) to \(k(D)\) and write \(p^r\) for the inseparable degree. The subfield lies in \(k(D)^{p^r}\). Indeed one factors off \(p\)-powers as long as the inclusion has zero differential, using that the kernel of the differential on a one-variable function field over the perfect field \(k\) is its subfield of \(p\)-powers. Each such step has degree \(p\) and the remaining extension is separable. Equivalently the separable morphism is from the \(p^r\)-twist of \(D\). Indeed the isomorphism \(k(D)\to k(D)^{p^r}\) given by \(p^r\)-powering acts by an automorphism on the perfect constant field \(k\) and preserves genus. By Riemann--Hurwitz the separable morphism has degree at most \((g-1)/(g(C)-1)\).

Writing \(q=p^s\), remove \(m=\lfloor r/s\rfloor\) whole \(q\)-powers by taking \(q^m\)-th roots of the pullbacks. This gives a \(k\)-embedding of function fields since \(q\)-powering fixes \(k\). The remaining morphism has degree at most \(p^{s-1}(g-1)/(g(C)-1)\). There are finitely many such morphisms over \(k\). Since \(k(C)/k\) is finitely generated, we can fix a finite list of generators. Their pullbacks have bounded pole degrees. There are finitely many possible effective pole divisors over \(k\) of bounded degree and each associated Riemann--Roch space is finite as a set. This proves the assertion. It also shows that if \(g<g(C)\) there is no nonconstant morphism.

\subsection{Proof of Theorem B}

If \(u=0\), (2) implies \(b\in j(C(k))\) and we take the constant map. Otherwise \(g>0\). Take \(S\) to be the set in (2). By (10)--(11) the points with values of degree at most the fixed \(M\) of Lemma 3.1 account for \(o(Q)\) points of \(S\), since their possible values form a fixed finite set. Thus \(|S^*|\ge\eta Q/2\) eventually. The values there cannot be constant, even with the constant depending on \(n\), by the uniformity in \(c\) of (10). Hence the morphism in (8) is nonconstant. (In particular, by \S{}4.2 this requires \(g(D)\ge g(C)\).)

Pass to a subsequence and write \(f_n=F^{m_n} f\) with \(f\) fixed as in \S{}4.2. Put \(a_n=m_n-e_n\) and pass to a further subsequence on which \(a_n\to a\) in \(\widehat{\mathbb Z}\) by stabilization of residues modulo each factorial. Then
\[
\psi(P)=F^{a_n}j(f(P))\quad(P\in S^*). \tag{12}
\]
Write \(j(f(P))=v(i(P))+d\) with \(v=f_*:B\to J\) and \(d=[f_* E_D-E_C]\in J(k)\). Negative exponents in (12) act only on points.

The subsets \(S^*\) may vary with \(n\), so (12) alone does not give pointwise agreement in the limit. Apply (10) to \(w_n=u-F^{a_n}v\) on \(B(k_n)\) with \(c=d-b\), \(\rho=\eta/2\). Its image has bounded size. A single positive integer \(R\), for instance the factorial of an integral upper bound, kills all these images. For every \(z\in B(\bar k)\) we have \(z\in B(k_n)\) and \(F^{a_n}v(z)=F^a v(z)\) for all sufficiently late indices. Consequently
\[
R(u-F^a v)(z)=0
\]
on the whole geometric point group. Its divisibility gives \(u=F^a v\). For \(P\in S^*\) we now have \(j(F^a f(P))+(b-d)=F^{a_n}j(f(P))\) by (12). It follows that \(j(C)\) and its translate by \(b-d\) have infinitely many common geometric points. Indeed the sets in (12) have unbounded size and \(f\) has finite fibres. A nonzero translation cannot carry three distinct points of \(j(C)\) back into \(j(C)\) by Lemma 2.1. Thus \(b=d\) and (3) holds. The converse follows from the Weil bound \(\# D(k_n)=q^n+O_g(q^{n/2})\) \cite[{Theorem 11.1}]{JV}.

\section{The formal part over a function field}

Let \(K=k(D)\) with full constant field \(k\). Denote the finite residue field at a closed point \(v\) of \(D\) by \(k(v)\). It embeds canonically in \(K_v\) as the roots of \(X^{\# k(v)}-X\), by Hensel's lemma. Use these embeddings to view \(\prod_v C(k(v))\) inside \(C(\mathbb A_K)\). We call the tuples in this product reduced.

\begin{stmt}{Proposition 5.1}
If \(x=(x_v)\in C(\mathbb A_K)\) and \(j(x)\in\overline{J(K)}\), then \(x\) is diagonal or reduced.
\end{stmt}

For odd characteristic or nonhyperelliptic \(C\) this implication also follows from Frobenius descent in \cite[{\S{}\S{}2--3}]{CV22}. In the hyperelliptic case in characteristic two, \cite[{Lemma 3.2, pp. 49--50}]{CV22} indicates a second Frobenius descent and omits the details. We give a proof using Lemma 2.1. It treats the hyperelliptic case in characteristic two without having to distinguish the two sheets by first derivatives.

\subsection{A compatible Taylor map}

Take \(t\in K\) with \(K/k(t)\) finite separable. For \(E=K\) or any \(K_v\), the elements \(1,t,\ldots,t^{p^r-1}\) form a basis over \(E^{p^r}\) for every \(r\ge1\). For \(K\) the degree follows by comparison with \(k(t)\) under Frobenius, and \(t\) is not a \(p\)-th power by separability. Locally \(K_v=k(v)((\pi_v))\) for a uniformizer, so the degree is immediate. If \(t\in K_v^p\), the inclusion \(K\subset K_v\) would factor through \(K_v^p\) because \(K/k(t)\) is separable and \(K_v/K_v^p\) purely inseparable. This contradicts the presence of a function of valuation one in \(K\). Thus in both cases \(t\) has degree \(p^r\) over \(E^{p^r}\).

There is a compatible \(k\)-algebra map \(\theta_h:E\to E[[h]]\), defined modulo \(h^{p^r}\) by
\[
\sum_{a=0}^{p^r-1} c_a t^a\longmapsto
\sum_{a=0}^{p^r-1} c_a(t+h)^a,\qquad c_a\in E^{p^r}. \tag{13}
\]
Indeed \((t+h)^{p^r}=t^{p^r}\) in the truncated ring. At smaller truncations all the required lower powers of Frobenius are fixed as well. These maps agree on \(K\) for every \(v\). Locally each truncation is continuous in the valuation topology on coefficients, by continuity of the coordinates in a finite-dimensional vector space over the complete subfield \(K_v^{p^r}\). The elements fixed by \(\theta_h\) in \(K_v\) are exactly \(k(v)\). In (13) a nonconstant polynomial in \(t\) of degree less than \(p^r\) has a nonzero coefficient at the highest occurring positive power of \(h\). Hence the fixed field is the intersection of the power subfields, which is \(k(v)\) by Laurent expansion.

For \(z\in J(E)\) let
\[
\partial_h z=\theta_h(z)-z\in J(E[[h]]) . \tag{14}
\]
The second term denotes constant extension. This is a group homomorphism with reduction zero at \(h=0\), because \(J\) and its law are defined over \(k\). Each truncation is continuous locally by (13), using affine charts at the specialized points and the regular group law. For \(y\in C(K_v)\), \(\partial_h j(y)=0\) exactly when \(y\in C(k(v))\). Use the embedding \(j\) and apply the fixed field assertion to affine coordinates.

\subsection{Recovering the point}

The group \(J(K)\) is finitely generated. Its elements are the \(k\)-morphisms \(D\to J\) by properness. If \(D\) has genus zero, then over \(\bar k\) it is a projective line, so every morphism to \(J\) is constant by \cite[{Corollary 3.8}]{AV}. Otherwise, after choosing a geometric base point, each morphism is a \(k\)-homomorphism \(B\to J\) composed with \(i\) plus a translation in \(J(k)\): this follows from the universal property over \(\bar k\) \cite[{Proposition 6.1}]{JV} and uniqueness of the homomorphism on differences, which descends it and then the translation to \(k\). Apply \cite[{Theorem 12.5}]{AV}.

Choose a sequence in \(J(K)\) converging to \(j(x)\), possible since the set of places is countable and local topologies are metrizable. Since \(J(K)/p^m J(K)\) is finite for every \(m\ge1\), a diagonal extraction yields a subsequence eventually constant modulo \(p^m J(K)\) for each \(m\). On formal points with reduction zero, multiplication by \(p\) at least doubles the order of vanishing, since its differential is zero. In regular parameters at the origin its power series have no terms of degrees zero or one. Thus for each \(m\), (14) on this subsequence is eventually constant modulo \(h^{2^m}\) over \(K\). The compatible values give
\[
U(h)\in J(K[[h]]),\qquad
U(h)_{K_v}=\partial_h j(x_v)\quad\text{for all }v . \tag{15}
\]
Indeed all the truncated values lie in the formal neighborhood of the origin, so one can pass to the limit in its coordinates. The equalities follow by local continuity. No assertion that a limit in \(K_v\) of arbitrary elements of \(K\) belongs to \(K\) is needed.

If \(U=0\) the tuple is reduced. Otherwise use two independent variables \(h_1,h_2\). The pair \((U(h_1),U(h_2))\) over \(K((h_1))((h_2))\) has nonzero distinct entries, by taking the first nonzero term of a regular local parameter at the origin of \(J\). After inclusion into \(K_v((h_1))((h_2))\) it is the image under (4) of
\[
(x_v,\theta_{h_1}(x_v),\theta_{h_2}(x_v)).
\]
It therefore lies in \(W^\circ\) already over \(K((h_1))((h_2))\). Apply Lemma 2.1 and take the first entry of the inverse triple. This gives one point of \(C(K((h_1))((h_2)))\) whose image at every \(v\) equals the constant series \(x_v\). The intersection of \(K((h_1))((h_2))\) with \(K_v\) inside the larger series field is \(K\), by coefficient comparison. Applying this to projective coordinate ratios shows that the point belongs to \(C(K)\) and gives every \(x_v\). This proves Proposition 5.1.

\section{The constant case and reduced descent}

Continue with \(K=k(D)\) and view \(C,J\) also as constant varieties over \(K\). Denote reduction by \(r\). For a constant proper variety \(Y\) this is the continuous retraction from \(Y(\mathbb A_K)\) to \(\prod_v Y(k(v))\). We use \(j\) to identify \(C\) with its image when intersecting sets. Define
\[
\mathcal R=\prod_v C(k(v)),\qquad
\mathcal M=\mathcal R\cap\overline{r(J(K))},\qquad
\mathcal E=\mathcal R\cap C(\mathbb A_K)^{\mathrm{\acute{e}t}} .
\]
Here \(\mathcal M\) is the Mordell--Weil sieve at all places. The last superscript denotes survival of descent by every torsor under a finite \'etale group scheme over \(K\), meaning that for each torsor there is a twist to which the tuple lifts adelically.

\begin{stmt}{Theorem D}
The sets \(\mathcal M\), \(\mathcal E\) and \(\mathcal R\cap C(\mathbb A_K)^{\mathrm{Br}}\) all equal
\[
\mathcal R\cap\overline{C(K)}
=r\big(\overline{C(K)}\big)=\overline{r(C(K))}. \tag{16}
\]
They consist precisely of the tuples of specializations of a single \(k\)-morphism \(D\to C\) followed by a single profinite power of \(F\). In particular this proves \cite[{Conjecture 1.1}]{CV24} for \(g(C)\ge2\) and confirms \cite[{Conjecture C}]{PV} for constant curves of genus at least two in their Jacobians. Moreover
\[
C(\mathbb A_K)^{\mathrm{Br}}=C(\mathbb A_K)\cap\overline{J(K)}
=\overline{C(K)}=C(K)\cup\mathcal M . \tag{17}
\]
\end{stmt}

\begin{proof}
By \cite[{Lemma 2.1}]{CV22}, reduced points of \(J\) are equivariant maps \(D(\bar k)\to J(\bar k)\). At each closed point take the value at a geometric point over it using the same embedding of the residue field in \(\bar k\). Equivariance then gives all conjugate values. Agreement on finitely many places is agreement on the corresponding finite union of orbits.

Every element of \(\overline{r(J(K))}\) is affine on \(i(D)\) in the sense of \S{}1.1. In fact every map \(D\to J\) is of that form as in \S{}5.2. Each relation
\[
\sum_l n_l i(P_l)=0,\qquad \sum_l n_l=0
\]
is respected by the values of every such map, and the equality passes to a pointwise limit because the list is finite and each value ranges over a finite residue group. As the differences generate \(B(\bar k)\) and each approximant commutes with Frobenius, the values on differences define a Frobenius-equivariant homomorphism \(u\). Writing \(\psi\) for the limit map, the difference \(b=\psi(P)-u(i(P))\) is independent of \(P\). For any \(\sigma\in\operatorname{Gal}(\bar k/k)\) we have
\[
\sigma(b)=\psi(\sigma P)-u(i(\sigma P))=b.
\]
Thus \(b\in J(k)\) even if \(D(k)\) is empty.

For a tuple in \(\mathcal M\) all values lie in \(j(C)\). Theorem B gives (3). Conversely, take a map \(f\) and an exponent \(a\) as in (3), and let \(P_f\in C(K)\) be the generic value of \(f\). Choose positive integers \(b_l\) tending to infinity in the ordinary sense and to \(a\) profinitely, for example by requiring \(b_l\equiv a\bmod l!\) and \(b_l\ge l\). Then
\[
F^{b_l}P_f\ \longrightarrow\
\big(F^a f(v)\big)_v\qquad\text{in }C(\mathbb A_K). \tag{18}
\]
Indeed in a projective chart with integral coordinate ratios at \(v\), raising a ratio to \(q^{b_l}\) raises the valuation of the difference from its constant residue lift by that factor, and the powers on the finite residue field eventually agree with \(F^a\). This works at every place, proving convergence in the product topology. Thus \(\mathcal M\subseteq\mathcal R\cap\overline{C(K)}\). The reverse inclusion and (16) for \(\mathcal M\) follow by continuity of \(r\), the fact that it fixes \(\mathcal R\), and \(\overline{r(C(K))}\subseteq\mathcal M\).

For the Brauer--Manin assertion use functoriality and \cite[{Proposition 2.2}]{CV22} for the constant abelian variety \(J\), which gives \(J(\mathbb A_K)^{\mathrm{Br}}=\overline{J(K)}\). Thus
\[
\overline{C(K)}\subseteq C(\mathbb A_K)^{\mathrm{Br}}
\subseteq C(\mathbb A_K)\cap\overline{J(K)} .
\]
The first inclusion uses reciprocity and closedness. Proposition 5.1 puts the last set inside \(C(K)\cup\mathcal M\), proving (17) and the reduced assertion. This also gives the conclusion of \cite[{Theorem 1.1}]{CV22} directly in the course of the argument.

Finally \cite[{Theorem 1.3}]{CV22} identifies the reduced points surviving pullbacks of \'etale isogenies of \(J\) with \(\mathcal M\). These torsors are among the tests for \(\mathcal E\), so \(\mathcal E\subseteq\mathcal M\). The full finite \'etale descent set is closed and contains \(C(K)\) \cite[{\S{}2.2}]{CV24}: for each torsor under a finite \'etale group scheme over \(K\), only finitely many twists can carry adelic points by \cite[{Theorem 8.4.6}]{Po}, and each twist is proper over \(K\), so the union of their adelic images is compact and closed. Hence it contains the limits in (18), giving the reverse inclusion. This conclusion concerns the reduced set. It does not assert that finite \'etale descent alone cuts out the closure in the full adelic space.

If there is no nonconstant \(k\)-morphism \(D\to C\), the reduced sets are precisely \(C(k)\). Conversely, a nonconstant morphism takes infinitely many geometric values and gives a reduced tuple outside the constant tuples.
\end{proof}

\section{All global function fields}

We complete the proof of Theorem A. Take the full field of constants \(k\) of \(K\). The smooth projective model of \(K\) over \(k\) is geometrically integral since \(k\) is perfect and algebraically closed in \(K\). This remains true of the model of any finite extension over its own full field of constants.

If \(X\) is nonisotrivial, \cite[{Theorem 1.1}]{CV26} gives \(X(\mathbb A_K)^{\mathrm{Br}}=X(K)\) for the stated smooth projective curves of genus at least two. No embedding in a Jacobian over \(K\) is required. This implies (1) by closedness.

Suppose \(X\) is isotrivial, so it becomes constant over a finite extension. By \cite[{Theorem 1.7}]{CPV}, the isotrivial case follows from Theorem D over a splitting extension (Section 4 of \cite{CPV} reduces to a rational divisor of degree one via \cite[{Remark 3.9}]{CPV}). For completeness we give the direct self-contained descent argument below, a variant of \cite[{Lemma 4.9}]{CPV} requiring no degree-one divisor over \(K\). A finite Galois extension \(L/K\) suffices to make \(X_L\) constant \cite[{beginning of \S{}4}]{CPV}. Indeed after adjoining constants defining the geometric model, the scheme of isomorphisms to that model is finite \'etale since the geometric automorphism group of a genus at least two curve is finite with zero tangent space. Finiteness follows also by using the tricanonical embedding and its projective stabilizer, whose Lie algebra is zero since the tangent bundle of the curve has negative degree. Thus an isomorphism exists over a separable extension, and we can take a Galois closure.

Write \(l\) for the full constant field of \(L\), \(X_L\simeq C_L\) with \(C/l\) a curve, and \(L=l(D')\) with \(D'/l\) a curve. The new base curve \(D'\) need not be an \'etale cover of the old one. The argument of \S{}6 works for this \(D'\) in every characteristic. In particular
\[
X_L(\mathbb A_L)^{\mathrm{Br}}=\overline{X(L)} .
\]
A tuple in \(X(\mathbb A_K)^{\mathrm{Br}}\) maps into the left side. Since \(L/K\) is finite separable, for any class over \(L\) the invariant sum at the extended tuple is the invariant sum for its corestriction \(\operatorname{cores}_{L/K}\) over \(K\), by compatibility of corestriction with evaluation and of local invariants with transfer. The extended tuple is Galois invariant. It therefore suffices to verify
\[
\overline{X(L)}^{\operatorname{Gal}(L/K)}
=\overline{X(K)} , \tag{19}
\]
matching \cite[{Lemma 4.9}]{CPV}.

Here is the direct proof of the limiting step in (19) (cf.~\cite[{Lemmas 4.7 and 4.9}]{CPV}). Because the isomorphism scheme \(\underline{\operatorname{Isom}}_l(C,C^\sigma)\) is finite over \(l\) and \(l\) is algebraically closed in \(L\), every \(L\)-point already lies in \(l\). Hence each descent isomorphism \(\xi(\sigma)\) has coefficients in \(l\), fixed by \(\#l\)-powering, so the \(\#l\)-power Frobenius \(F_l\) of \(C\) commutes with \(\xi(\sigma)\) and with the field action even when \(\sigma\) acts nontrivially on \(l\) (without needing to enlarge \(l\) or \(L\)). By (17)--(18) over \(L\), a nondiagonal tuple under consideration is a limit of \(F_l^{b_j}P\) for a fixed \(P\in X(L)\). For \(\sigma\in\operatorname{Gal}(L/K)\) the sequence \(F_l^{b_j}\sigma P\) has the same limit. At each fixed place the reductions eventually coincide. Frobenius permutes the points of the finite residue field, so the reductions of \(P\) and \(\sigma P\) agree there. The two associated morphisms \(D'\to C\) agree at every closed point with values in its residue field. They are equal by separatedness and reducedness, proving \(P\in X(K)\). All its displayed iterates descend as well. An invariant diagonal tuple descends immediately. Finally the inclusion of adelic spaces is a topological embedding, since the source is compact and the target Hausdorff. This proves the required inclusion in (1), and the reverse follows from reciprocity and closedness.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}